\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={The Value of Private Message Capacity: Algebraic Criteria and a Hierarchy of Rates},pdfauthor={Tohid Atashbar}]{hyperref}
\DeclareTextCommandDefault{\textasteriskcentered}{\ensuremath{*}}
\DeclareTextCommandDefault{\textbullet}{\ensuremath{\bullet}}
\DeclareTextCommandDefault{\textsection}{\ensuremath{\mathsection}}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}

\title{The Value of Private Message Capacity\\[0.6ex] \large Algebraic Criteria and a Hierarchy of Rates}
\author{Tohid Atashbar\thanks{The views expressed in this paper are those of the author and do not necessarily
represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version v1.0, 11 December 2026}

\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
\noindent How fast does the best equilibrium-guaranteed payoff improve as a designer gains more private messages? For every integer $d\ge2$, we construct a fixed, finite binary-action game with strategic complementarities and a strictly increasing adoption objective in every state. The gap between the best payoff with $K$ messages per player and its supremum over all finite experiments is of order $K^{-d}$. The game has $2d$ players, a rational uniform prior, and $3d+1$ states. The lower bound allows any finite joint private signal structure and any resulting outcome; it does not impose a target distribution. The upper bound uses ordinary finite signals, with strict incentives at every prescribed activation. Every fixed optimal target law in these games nevertheless requires order $1/\varepsilon$ messages to achieve total variation error $\varepsilon$. Conversely, outside a proper algebraic exceptional set of payoff tables, a logarithmic budget suffices uniformly over every limiting law at a fixed prior; on an open set of two-player games this order is also necessary for the value. For a fixed ordered lift and fixed activation offsets, a local Smith form gives the exact order of the smallest incentive deficit. For two players, bounded, logarithmic, and inverse-error are the only possibilities, even for approximation of a fixed limiting law.
\end{abstract}



\section{Introduction}

A designer can recommend adoption to different agents at different signals. In a coordination game, however, an agent may follow that advice only after enough other agents can be expected to adopt. If the designer evaluates the least favorable equilibrium, each recommendation in the eventual adoption outcome needs a place in a sequence of strict best responses starting from universal nonadoption. The number of distinct messages limits the length of that sequence.

The problem here is the rate of convergence of the \emph{optimal payoff}. For each integer $d\ge2$, we give a game in which a designer who wants more adoption in every state needs order $\varepsilon^{-1/d}$ messages per agent to get within $\varepsilon$ of the limiting value. For $d=2$ and $d=3$, the losses are respectively of orders $K^{-2}$ and $K^{-3}$. The game and prior do not change with the desired accuracy. These lower bounds are not artifacts of requiring a specified adoption distribution: the designer can choose any finite private experiment and accept any outcome. No finite alphabet attains the limiting value in these games.

The proof uses two ingredients. First, a weighted sum of the agents' activation gains and the designer's payoff identifies a small menu of near-optimal state/order pairs. Second, a sequence of signed gain sums tracks the probability of partly completed adoptions. The first of these sums limits the amount that can pass one type at a time, and each successive sum can use probability that has passed the preceding tier. The upper bound realizes these transfers directly by assigning actual joint signal profiles. The hierarchy is an existence result for fixed games, not a classification of all exceptional rates. Our second result explains why these examples require special payoff restrictions: outside a proper algebraic exceptional set, every limiting law at a fixed prior admits a uniform logarithmic budget, with no common dominance state needed. For two players we also give a full classification, including the exceptional payoff tables and fixed-target approximation.

\paragraph{Related work.}
Bergemann and Morris \cite{bm} characterize outcomes attainable under some equilibrium using Bayes correlated equilibrium. Recommending actions directly is not generally enough when equilibrium selection is adverse. Mathevet, Perego, and Taneva \cite{mpt} study information design with multiple equilibria. For binary-action supermodular games, Morris, Oyama, and Takahashi \cite{mot} characterize smallest-equilibrium implementation using sequential obedience and identify message cardinality as a separate question in Section 6.5. Their supplement shows that a bound on the number of types is restrictive when the dominance state is unlikely (Proposition B.5) and gives an outcome that satisfies strict sequential obedience but is not exactly implementable by any information structure (Section B.2.7); its Section B.2.4 notes that a finite version of their construction, with a uniform offset, implements an outcome with strict slack exactly, with a number of types that depends on that slack and on the prior of the dominance state. We use the sequential obedience logic but ask a quantitative question about the designer's optimal value, not whether a specified outcome is exactly implementable. Li, Song, and Zhao \cite{lsz} find, for every number $K$ of signals, the unique optimal information structure with at most $K$ signals in a regime-change game with a continuum of agents, and obtain the unconstrained optimum as its limit as $K$ grows. Aybas and Turkel \cite{at} study the value of coarse communication in a persuasion setting; the rate here comes from sequential incentives across multiple agents rather than the number of Bayes-plausible posterior beliefs alone. The companion papers \cite{rate,decision} show that every limiting outcome law can be approximated within total variation $\varepsilon$ with order $1/\varepsilon$ messages per player, uniformly over targets and without a common dominance state; since the designer's payoff is linear in the outcome law, the same order bounds the loss in value. They also give a fixed two-player game and target law for which that order is necessary, and a decision procedure for whether finite messages suffice. Their necessity example concerns a specified outcome law; the objective that it corresponds to is not increasing in adoption. The present contribution is the hierarchy of power rates below that worst case, the distinction between value and fixed-target rates, and an algebraic argument establishing generic logarithmic approximation.

\section{Environment and statement}

There are finitely many players and states, with a full-support prior. Each player chooses $0$ or $1$. In state $\theta$, player $i$'s gain from choosing $1$ rather than $0$ is $g_i(\theta,S)$ if the set of other adopters is $S$. Gains are nondecreasing in $S$. The designer's payoff is $w_\theta(S)$, where now $S$ is the set of all adopters. An experiment draws a joint vector of private labels conditional on the state; no public message is required. Each player receives at most $K$ labels. Let $V_K$ denote the supremum of the expected designer payoff in the least equilibrium, over these experiments. Let $V_* = \sup_K V_K$. Thus $V_*$ is the supremum over all finite experiments; by the pooling argument in \cite{decision}, infinite or measurable type spaces do not raise it. Since an experiment with at most $K$ labels also has at most $K+1$, the sequence $V_K$ is nondecreasing. This also describes the worst pure-equilibrium payoff for a monotone objective. Indeed the least pure equilibrium is componentwise below any other pure equilibrium; the same iteration forces each of its adopting labels to take action $1$ in any mixed equilibrium.

To find the least equilibrium, set all labels to action $0$ and switch one positive-probability label at a time if its gain from adopting is strictly positive given the labels already switched. Monotonicity makes earlier switches permanent. At termination unswitched labels have nonpositive gains, so this is an equilibrium. Any label switched by the procedure must adopt in every equilibrium by induction, giving the least equilibrium. In particular, a prescribed activation sequence with strictly positive gains and nonpositive final gains for all remaining labels implements the prescribed outcome, even if some types might switch earlier in a simultaneous iteration. We use \emph{unconditional} activation gains: a type's conditional gain multiplied by its probability.

\begin{theorem}\label{thm:main}
For every integer $d\ge2$ there is a rational game with $2d$ players, $3d+1$ equally likely states and $w_\theta(S\cup\{i\})>w_\theta(S)$ for every $i\notin S$ and every $\theta$. There are constants $0<c_d<C_d<\infty$ such that
\[
 V_*-V_K\ \ge\ c_dK^{-d}\quad\text{for every }K\ge1,\qquad
 V_*-V_K\ \le\ C_dK^{-d}\quad\text{for every }K\ge4d ;
\]
one may take $c_d=1/(67d^2(3d+1))$ and $C_d=\tfrac32(2d)^d/(3d+1)$. The lower bound holds for the payoff of every single experiment with at most $K$ labels per player, so no finite experiment attains $V_*=4/(3d+1)$. Consequently the least $K$ with $V_*-V_K\le\varepsilon$ is $\Theta_d(\varepsilon^{-1/d})$ as $\varepsilon\downarrow0$.
\end{theorem}

\section{Payoffs and the ordered optimum}\label{sec:payoffs}

Write $\ell=d-1$. Players are $A,B$ and pairs $C_j,D_j$, $1\le j\le\ell$. Table~\ref{tab:table} specifies each state's ordered list of designated adopters and their gains if they adopt in that order. The prior of each state is $p=1/(4+3\ell)$. For a designated player, subtract $10$ from its listed gain for each earlier player in that state's list who has not adopted. An undesignated player's gain is always $-10$. Equivalently, set action-$0$ payoffs to zero and use these differences as action-$1$ payoffs. These formulas specify every payoff in the game and give strategic complementarities.

Let $T_\theta$ be the set of designated adopters. For any set $S$ use
\[
 w_\theta(S)=\tfrac{1}{10}|S|+
    \bigl(v_\theta-\tfrac{1}{10}|T_\theta|\bigr)\mathbf 1\{T_\theta\subseteq S\},
\]
where $v_\theta$ is in the last column. Every completion bonus is positive, so adding an adopter increases the payoff by at least $1/10$.

\begin{table}[ht]
\centering
\caption{The game. Superscripts give gains in the displayed order.}\label{tab:table}
\begin{tabular}{@{}lll@{}}
\toprule
State & Designated order with gains & Designer payoff $v_\theta$ at completion\\
\midrule
$G$ & $A^{+1}, B^{+1}$ & $1$\\
$M$ & $B^{-1}, A^{-1}$ & $3$\\
$H$ & $A^{-2}, C_1^{+1}$ & $1/2$\\
$W$ & $B^{-1}$ & $1$\\
$E_j$ & $C_j^{-1},D_j^{+1}$ & $1$\\
$F_j$ ($j<\ell$) & $D_j^{-1}, A^{-2}, C_j^{+1}, C_{j+1}^{+1}$ & $1$\\
$F_\ell$ & $D_\ell^{-1}, A^{-1}, C_\ell^{+1}$ & $1$\\
$U_j$ & $C_j^{-1}$ & $2$\\
\bottomrule
\end{tabular}
\end{table}

For any experiment and legal activation sequence, each realized state and tuple of labels defines an \emph{ordered outcome}: the state together with the ordered list of players who eventually adopt in that realization. The realized gain of an adopting player is its gain evaluated at the earlier adopters in the list. Nonadopters contribute zero. Put weight $2$ on $A$ and each $C_j$, and weight $1$ on $B$ and each $D_j$. Denote these weights by $\lambda_i$. For each ordered outcome $o$ in state $\theta$, its score is
\[
 w_\theta(S_o)+\sum_i\lambda_i g_i(o),
\]
where $S_o$ is the set of all adopters in $o$, and $g_i(o)$ denotes the realized activation gain or zero.

The maximum score is $4$ at $G$ and zero at every other state. In $G$ only the full designated order maximizes. In $H$ only the empty order maximizes. In all other states both the designated full order and the empty order maximize, and no other order does. To check this, first remove any outsider: its gain is $-10$, its removal leaves other gains unchanged, and it lowers the designer payoff by only $1/10$. If the remaining ordered list of designated players is not an initial segment of the designated order, some realized gain loses at least $10$. The unpenalized score for any subset is at most $1/10$ per player plus the weighted positive gains, at most $4.4$ for a proper subset, while for the full set the listed score is at most $4$. The penalty therefore makes such an order strictly suboptimal. For nonempty proper initial segments, all states except $G$ have cumulative weighted gain at most $-1$; the designer payoff of such a segment is at most $3/10$. At $G$ the first adopter alone scores $2.1<4$. Direct addition gives the claimed scores for the full and empty orders. In particular the deficit on the full designated order of $H$ is $3/2$. The smallest positive deficit is $\delta=9/10$, attained in $M$ after $B$ alone and in $F_j$ after $D_j$ alone; every realized gain in every ordered outcome has absolute value at most $R=29$.

Call an ordered outcome \emph{efficient} if it attains the maximum in its state; this term refers only to the score defined above. Write $G_i(t)$ for the accumulated unconditional gains over the labels of player $i$ activated through step $t$, including step $t$. Each step is strictly profitable, so $G_i(t)$ is nonnegative and nondecreasing. Writing $T$ for the final step, $\Delta=4p-\mathbb E[w]$ satisfies the exact identity
\begin{equation}\label{eq:deficit}
 \Delta=\mathbb E[\text{score deficit}]+\sum_i\lambda_i G_i(T).
\end{equation}
Thus $4p$ is an upper bound, and the mass of all nonmaximizing ordered outcomes is at most a game-dependent constant times $\Delta$. All $G_i(t)$ are also bounded by $\Delta/\lambda_i$. These statements apply to any actual signals.

\section{Lower bound: each tier can multiply capacity only by order \texorpdfstring{$K$}{K}}\label{sec:lower}

Fix a finite experiment with at most $K$ labels per player and a legal activation sequence with steps $1,\dots,T$. A \emph{realization} $\omega$ is a state together with a tuple of labels of positive probability $P(\omega)$. For $0\le t\le T$ let $A_t(\omega)$ be the set of players whose label in $\omega$ is activated at one of the steps $1,\dots,t$; thus $A_T(\omega)$ is the set of adopters and the order of activation is the ordered outcome of $\omega$. For $i\in A_T(\omega)$ write $g_i(\omega)$ for the gain of $i$ in the state of $\omega$ against the players activated before $i$ in $\omega$. The unconditional gain of a label at its own step is the sum of $P(\omega)g_i(\omega)$ over the realizations carrying it, so
\begin{equation}\label{eq:cutsum}
 G_i(t)=\sum_{\omega}P(\omega)\,g_i(\omega)\,\mathbf 1\{i\in A_t(\omega)\},\qquad 0\le G_i(t)\le G_i(T)\le \Delta/\lambda_i ,
\end{equation}
the bounds being those of \eqref{eq:deficit}. Let $N$ be the probability of the realizations whose ordered outcome is not efficient; by \eqref{eq:deficit}, $N\le\Delta/\delta$. Let $f_j$ be the probability of the realizations in state $F_j$ whose ordered outcome is the full designated order, put $f_0=0$, and let $\gamma$ be the probability of the realizations in state $G$ with ordered outcome $(A,B)$. Since every other order in $G$ is not efficient, $\gamma\ge p-N$.

\begin{lemma}[Cut inequalities]\label{lem:cuts}
For every finite experiment with at most $K$ labels per player,
\[
 \text{\rm(i)}\quad f_j\le K\bigl(f_{j-1}+2RN\bigr)\quad(1\le j\le\ell),\qquad
 \text{\rm(ii)}\quad \gamma\le K\Bigl(2\sum_{j=1}^{\ell}f_j+2RN+\tfrac12\Delta\Bigr).
\]
\end{lemma}

\begin{proof}
(i) Fix $j$ and a cut $t$, and put $\varphi(\omega,t)=-g_{C_j}(\omega)\mathbf 1\{C_j\in A_t(\omega)\}-g_{D_j}(\omega)\mathbf 1\{D_j\in A_t(\omega)\}$. By \eqref{eq:cutsum}, $\sum_\omega P(\omega)\varphi(\omega,t)=-G_{C_j}(t)-G_{D_j}(t)\le0$. If the ordered outcome of $\omega$ is efficient, it is empty or the full designated order of its state, and Table~\ref{tab:table} gives $\varphi(\omega,t)$: in $E_j$ it is $1$ if $C_j\in A_t(\omega)\not\ni D_j$ and $0$ otherwise; in $F_j$ it is $1$ if $D_j\in A_t(\omega)\not\ni C_j$ and $0$ otherwise, whatever the positions of the other adopters; in $U_j$ it is $1$ or $0$; in $F_{j-1}$ (for $j>1$) it is $-1$ if $C_j\in A_t(\omega)$ and $0$ otherwise; in every other state it is $0$, because $C_j$ and $D_j$ are not designated there, or, in $H$ for $j=1$, because the only efficient order is empty. If the ordered outcome of $\omega$ is not efficient, $|\varphi(\omega,t)|\le2R$. Let $O_j(t)$ be the probability of the realizations in $F_j$ with the full designated order and $D_j\in A_t(\omega)\not\ni C_j$. Then
\[
 O_j(t)-f_{j-1}-2RN\ \le\ \sum_\omega P(\omega)\varphi(\omega,t)\ \le\ 0 .
\]
Now let $a$ be a label of $A$ that is activated, at step $\tau$ say. In a realization in $F_j$ with the full designated order whose $A$ label is $a$, the label of $D_j$ is activated before step $\tau$ and the label of $C_j$ after it. These realizations are therefore counted in $O_j(\tau-1)$ and have probability at most $f_{j-1}+2RN$. Every realization counted in $f_j$ carries exactly one label of $A$, and that label is activated. Summing over the at most $K$ labels of $A$ gives (i).

(ii) Put $\psi(\omega,t)=g_A(\omega)\mathbf 1\{A\in A_t(\omega)\}-g_B(\omega)\mathbf 1\{B\in A_t(\omega)\}$, so that $\sum_\omega P(\omega)\psi(\omega,t)=G_A(t)-G_B(t)\le G_A(T)\le\Delta/2$. On efficient ordered outcomes: in $G$, $\psi=1$ if $A\in A_t(\omega)\not\ni B$ and $0$ otherwise; in $M$, $\psi=1$ if $B\in A_t(\omega)\not\ni A$ and $0$ otherwise; in $W$, $\psi\in\{0,1\}$; in $F_j$, $\psi\ge-2$ if $A\in A_t(\omega)$ and $\psi=0$ otherwise; in all other cases $\psi=0$. Otherwise $|\psi|\le2R$. With $O_G(t)$ the probability of the realizations in $G$ with order $(A,B)$ and $A\in A_t(\omega)\not\ni B$,
\[
 O_G(t)-2\sum_{j}f_j-2RN\le\tfrac12\Delta .
\]
A realization in $G$ with order $(A,B)$ whose $B$ label is activated at step $\tau$ is counted in $O_G(\tau-1)$. Summing over the at most $K$ labels of $B$ gives (ii).
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]
By Lemma~\ref{lem:cuts}(i) and induction, $f_j\le2RN(K+\dots+K^j)\le2RN\,jK^j$. Insert this in (ii) and use $p-N\le\gamma$, $N\le\Delta/\delta=10\Delta/9$, $R=29$ and $\sum_{j\le\ell}jK^j\le\tfrac12\ell(\ell+1)K^\ell$:
\[
 p\ \le\ \Delta\Bigl[\tfrac{10}{9}+\tfrac K2+\tfrac{580}{9}K+\tfrac{580}{9}\,\ell(\ell+1)K^{\ell+1}\Bigr]\ \le\ 67\,d^2K^{d}\,\Delta .
\]
Hence $4p-\mathbb E[w]\ge c_dK^{-d}$ with $c_d=p/(67d^2)$ for every experiment with at most $K$ labels per player and every $K\ge1$; in particular no finite experiment has payoff $4p$. The bound is over all joint laws of labels: realizations with partial adoption, with adopters outside the designated set, or with a different order are exactly those counted in $N$, and types of one player that switch at different steps are separated by the cuts.
\end{proof}

\section{Upper bound: a private experiment that uses the full chain}\label{sec:upper}

Fix an integer $q\ge3$. For $j<\ell$ write $a_j=2$ and put $a_\ell=1$. Set
\begin{equation}\label{eq:masses}
  u=\frac{p}{q},\quad
  h=\frac{u}{2+\sum_{j=1}^{\ell}a_j q^j},\quad
  b_j=q^{j-1}h.
\end{equation}
We first specify a weak construction in which all unconditional activation gains exactly balance. Every ordered mass specified here is implemented as a joint label tuple: assign to each adopter the private label of its scheduled activation, and give all nonadopters their player's one low label. Each unused portion of a state's prior goes to a tuple of all low labels. Labels at different activations are distinct for the same player.

\paragraph{Seed.} Use $H$ mass $h$ and a $G$ mass $2h$. Give their $A$ players the same first label, so the total gain is zero. Postpone $B$ in $G$ to the first main $B$ activation, and let the $C_1$ gain from $H$ enter the first tier.

\paragraph{Tier $j$.} Make $q$ successive groups of labels, each with one activation of $C_j$, then $D_j$, then $A$. In the first group, the $C_j$ gain is $b_j$, supplied by $H$ for $j=1$, and by the $q$ packets of $F_{j-1}$ carried over from the preceding tier for $j>1$. In subsequent groups it is the $C_j$ gain from the preceding group's $F_j$ packet. Use the gain to open an $E_j$ packet of mass $b_j$. Its positive $D_j$ gain pays for starting an $F_j$ packet of the same mass. Its negative $A$ gain is offset by a fresh $G$ packet of mass $a_j b_j$ whose $B$ activation is postponed. For each $F_j$, schedule its $C_j$ as just described in the next group; in the last group use one additional $C_j$ label and a $U_j$ packet of mass $b_j$ instead of starting a new $E_j$. When $j<\ell$, schedule the $C_{j+1}$ of every $F_j$ packet at the first $C_{j+1}$ label of the next tier. This is after its required $C_j$ predecessor, including for the last packet. It supplies exactly $qb_j=b_{j+1}$ there. All the $A$ gains at this tier balance independently.

\paragraph{Main pair.} After the seed and all tiers, a total $G$ mass $2h+\sum_j q a_j b_j=u$ is waiting for its $B$ label. At that label pair it with $M$ mass $u$ starting at $B$. Its $A$ label pays for the opening of another $G$ mass $u$. Repeat this bridge $q-1$ times, then use a last $B$ label to spend the final $G$ gain on $W$ mass $u$. The total $G$ mass is $qu=p$. The total $M$ mass is $(q-1)u<p$. The masses in each of $E_j,F_j$ are $qb_j\le u$; those in $H,U_j,W$ also do not exceed $u$. Hence all rows have the prescribed prior. There are $(\ell+1)q$ active $A$ labels, at most that many active labels for every other player, and one low label per player.

In chronological order the active labels are
\[
 \alpha_0;\ \ \bigl(c_{j,1},d_{j,1},\alpha_{j,1},\dots,c_{j,q},d_{j,q},\alpha_{j,q},c_{j,q+1}\bigr)_{j=1,\dots,\ell};\ \ \beta_1,\alpha'_1,\beta_2,\dots,\alpha'_{q-1},\beta_q ,
\]
and the packets are $H(\alpha_0,c_{1,1})$; $G(\alpha_0,\beta_1)$ and $G(\alpha_{j,g},\beta_1)$; $E_j(c_{j,g},d_{j,g})$; $F_j(d_{j,g},\alpha_{j,g},c_{j,g+1},c_{j+1,1})$, without the last label when $j=\ell$; $U_j(c_{j,q+1})$; $M(\beta_k,\alpha'_k)$ and $G(\alpha'_k,\beta_{k+1})$ for $k<q$; $W(\beta_q)$. In every packet the labels are listed in the designated order of its state and occur in that order in the schedule, so each adopter's realized gain is its listed gain.

The only used ordered outcome with a positive score deficit is the designated $H$ packet. All activation gain sums are zero, and all other mass is on efficient outcomes. The weak payoff loss is therefore exactly $(3/2)h$. It is of order $q^{-(\ell+1)}$. Weak balances by themselves do not establish implementation, since a zero-gain label need not adopt in the least equilibrium.

\paragraph{Strict incentives.}
For a factor $\xi\in(0,1)$, keep all $G$ packets unchanged and multiply all $M,W,H$ packets by $\xi$. At each $C_j$ activation use the same positive incoming packets as in the weak construction, but with their actual masses; make its outgoing $E_j$ packet (or its final $U_j$ packet) only $\xi$ times the resulting credit. Let each $D_j$ at its $E_j$ completion start an $F_j$ of mass $\xi$ times the actual $E_j$ mass. This defines all masses in chronological order, even when a packet has an additional late recipient; a packet's mass is assigned when it begins and is used at each later label. Every packet other than $G$ now has positive mass strictly below its weak mass, and these masses converge to their weak values as $\xi\uparrow1$. Every $C_j,D_j$ step is strictly profitable because it spends only a strict fraction of what is received. The $A,B$ steps are strictly profitable because their real $G$ gains are unchanged while their debits fall. Low labels have strictly negative final gains: they occur either at all-low tuples outside $G$, where every player's gain against all low is negative, or for players outside the corresponding designated set, whose gain is always $-10$. Inside $G$ only the outsiders can receive a low label because all $G$ mass is used. This argument checks the actual posterior incentive multiplied by each type's probability, not merely the net gain across all types of one player.

One explicit choice is $\xi=1-h$. The actual mass of any $E_j,F_j,U_j$ packet is at least $\xi^{2\ell q+3}$ times its weak mass: a multiplication costs one factor of $\xi$, and summing incoming packets preserves the worst bound on their ratios. The total weak mass of these packets is at most $3u$, by \eqref{eq:masses}. Their designer payoffs are at most $2$, so their total payoff reduction is bounded by $6u(2\ell q+3)h=O_d(h)$. Reductions in $M,W,H$ are also $O(h)$. This gives an explicit sequence of strict rational experiments at the claimed rate.

The masses of the strict experiment are polynomials in $\xi$, so its payoff tends to $4p-(3/2)h$ as $\xi\uparrow1$; it uses $(\ell+1)q+1$ labels for $A$ and no more for any other player. Hence $V_K\ge4p-(3/2)h$ whenever $K\ge(\ell+1)q+1$. Together with $V_K\le4p$ this gives $V_*=4p$. For $K\ge4d$ take $q=\lfloor(K-1)/d\rfloor$; then $q\ge3$, $q\ge K/(2d)$ and $h\le p/q^{d}$, so $V_*-V_K\le\tfrac32p(2d)^dK^{-d}$. The lower and upper bounds prove Theorem~\ref{thm:main}.

\section{A fixed optimal target can be much harder}\label{sec:fixed}

The hierarchy does not come from a single target law that is easier to approximate. In fact it gives the opposite result.

\begin{proposition}\label{prop:fixed}
In the game of Theorem~\ref{thm:main}, let $\nu$ be a law on states and adopter sets that is a limit of least-equilibrium outcome laws of finite experiments and has value $V_*$.
\begin{enumerate}
\item There are $c(\nu)>0$ and $\varepsilon_0>0$ such that, for $\varepsilon<\varepsilon_0$, every finite experiment whose least-equilibrium outcome law is within total variation $\varepsilon$ of $\nu$ gives at least $c(\nu)/\varepsilon$ labels to player $A$ or to player $B$. Conversely, order $1/\varepsilon$ labels per player suffice \cite[Theorem~2]{decision}.
\item Let experiments with at most $K$ labels per player have losses $\Delta_K\le CK^{-d}$ for all large $K$. Then there are constants $0<c'<C'$, depending only on $d$ and $C$, with $c'K^{j-d}\le f_j\le C'K^{j-d}$ for $1\le j\le\ell$ and all large $K$, where $f_j$ is the probability of the full designated order in $F_j$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The payoff $w$ takes values in $[0,3+d/5]$, so an outcome law within $\varepsilon$ of $\nu$ has $\Delta\le(3+d/5)\varepsilon$, and $N\le10\Delta/9$. Write $\nu_j$ for the $\nu$-probability of state $F_j$ with adopter set $T_{F_j}$. In the experiment, the probability of that event differs from $\nu_j$ by at most $\varepsilon$ and from $f_j$ by at most $N$, since any other order of the same set is not efficient. If some $\nu_j$ is positive, let $j$ be the least such index. Then $f_j\ge\nu_j-\varepsilon-N$ and $f_{j-1}\le\varepsilon$, and Lemma~\ref{lem:cuts}(i) gives $\nu_j-\varepsilon-N\le K(\varepsilon+2RN)$, that is, $K\ge c\,\nu_j/\varepsilon$ for small $\varepsilon$; here $K$ may be taken to be the number of labels of $A$. If every $\nu_j$ is zero, then $f_j\le\varepsilon$ for all $j$, and Lemma~\ref{lem:cuts}(ii) with $\gamma\ge p-N$ gives $p-N\le K(2\ell\varepsilon+2RN+\Delta/2)$, so the number of labels of $B$ is at least $c/\varepsilon$.

The converse also follows from the uniform-shift compiler: replicate a weak ordered lift with equal weights over $K$ starting positions. This is in substance the finite version with a uniform offset of the construction of Morris, Oyama, and Takahashi, noted in Section B.2.4 of their supplement \cite{mot}. All interior labels have the aggregate nonnegative gain, and the finitely many boundary labels have total deficient gain $O(1/K)$. Lemma~\ref{lem:repair} below, with $\eta=1/K$, repairs these gains at total variation cost $O(1/K)$ with a bounded number of additional labels per player.

(2) By Lemma~\ref{lem:cuts}(i), $f_j\le2RN\,jK^j\le C'K^{j-d}$. In particular $\sum_{j<\ell}f_j=O(K^{-2})$. By Lemma~\ref{lem:cuts}(ii), $p-N\le K(2\sum_jf_j+2RN+\Delta/2)$, hence $f_\ell\ge p/(2K)-O(K^{-2})$, which is the claim for $j=\ell$ because $\ell-d=-1$. If $f_j\ge c'K^{j-d}$ for some $j\ge2$, then Lemma~\ref{lem:cuts}(i) gives $f_{j-1}\ge f_j/K-2RN\ge c'K^{j-1-d}-O(K^{-d})$, and the first term dominates because $j-1\ge1$. Induction downward on $j$ finishes the proof.
\end{proof}

For example, the target with only the full $G$ and $M$ orders at mass $p$ is a limit of the construction in Section 5. Approaching this fixed law uses a linear budget in inverse error. To approach its \emph{value} much faster, the construction deliberately changes the outcome law with $K$, using the intermediate states at different scales. Proposition~\ref{prop:fixed} says no other fixed optimal target avoids this distinction.

\section{A general logarithmic certificate}\label{sec:certificate}

This section gives a complementary upper bound for general games, without assuming a state where adoption is strictly dominant for all players. A \emph{limiting law} is a limit of least-equilibrium state/action laws of finite experiments at the given prior. An \emph{ordered lift} is a finite list of atoms; atom $a$ has a mass $x_a>0$, a state, a final adopter set, and an order of those adopters. Its \emph{target} is the state/action law obtained by forgetting the orders. The lift has the correct prior; the aggregate ordered gain $\gamma_i=\sum_a x_a c_{ia}$ of every player is nonnegative, where $c_{ia}$ is player $i$'s gain at its place in the order of $a$ (zero if $i$ is absent from $a$); and for every player the sum, over the atoms from which it is absent, of $x_a$ times its gain against the final adopter set is nonpositive. A player is \emph{active} if it appears in some atom and \emph{binding} if it is active and $\gamma_i=0$. Let $R$ be the set of \emph{reachable} players: start from the empty set and add, as long as possible, any player whose gain against the set already formed is positive in some state. We require every active player to be in $R$. This is no restriction for limiting laws. By monotonicity and induction along the activation order, no label of a player outside $R$ is switched in any finite experiment. Moreover every limiting law is the target of an ordered lift: order the eventual adopters of each realization of a finite experiment along a legal activation sequence, sum the strict activation inequalities and the final inequalities of the unswitched labels, and pass to the limit.

For each atom choose distinct increasing integer offsets $s_{ia}$ for its ordered adopters, starting at zero. Form the polynomial matrix
\[
 M_{ia}(X)=x_a c_{ia}X^{s_{ia}}
\]
on the binding active players. Set absent entries to zero. By definition $M(1)\mathbf 1=0$. The all-ones vector indexes atoms, not players.
\begin{theorem}\label{thm:log}
If there are real polynomials $q_a$ such that
\[
        M(X)q(X)=0,\qquad q_a(1)=1\quad\text{for every }a,
\]
the target of the lift is approximable in total variation $\varepsilon$ in a least equilibrium using $O(\log(1/\varepsilon))$ private labels per player. In particular the conclusion holds if $M(1)$ has full row rank. For rational payoffs, a rational prior and a rational designer objective that is linear in the state/action law, it can be decided in time polynomial in the size of the explicit payoff table whether some ordered lift whose target attains $V_*$ satisfies this full-row-rank condition.
\end{theorem}

\begin{lemma}[Repair with a fixed strict seed]\label{lem:repair}
Suppose an ordered finite table has the correct prior, obedient final low labels and only reachable active players, but has total negative unconditional gain $b$, summed over its proposed high labels. There is a constant $C$, depending on the game and the prior only, such that for every $\eta>0$ with $C(b+\eta)\le1$ it can be made strictly implementable at total variation cost at most $C(b+\eta)$, by adding only a game-dependent number of labels per player. The constants do not depend on the number of high labels.
\end{lemma}
\begin{proof}
Let $i_1,\dots,i_m$ be the reachable players in an order of the closure, let $\theta_k$ be a state with $\kappa_k:=g_{i_k}(\theta_k,\{i_1,\dots,i_{k-1}\})>0$, and let $D$ bound all gains. Every active player of the table is one of the $i_k$.

\emph{Seed.} Fix masses $m_1>\dots>m_m>0$ with $\kappa_km_k>2D\sum_{j>k}m_j$, small enough that their total in each state is below its prior. The seed experiment has one witness atom for each $k$: state $\theta_k$, mass $m_k$, the players $i_1,\dots,i_k$ carry their seed labels $\sigma_{i_1},\dots,\sigma_{i_k}$, and every other player carries a label used on this atom only. The rest of the prior is put on labels that reveal the state. Switching $\sigma_{i_1},\dots,\sigma_{i_m}$ in this order is legal: when $\sigma_{i_k}$ is switched its gain is at least $\kappa_km_k-D\sum_{j>k}m_j>\kappa_km_k/2$. Let $\nu^{\rm s}$ be the least-equilibrium law of the seed. The number of labels of the seed depends on the game only.

\emph{Mixture.} Let $G_h$ be the gain of the high label $h$ of the table in the proposed order, so that $b=\sum_hG_h^-$. Choose numbers $d_h\ge0$ with $\kappa_kd_h>G_h^-$ whenever $G_h\le0$, where $i_k$ is the owner of $h$, and with $\sum_hd_h\le b/\min_k\kappa_k+\eta$; this is possible whatever the number of labels. Let $\delta=C(b+\eta)\le1$ with $C$ so large that $\sum_{h\text{ of }i_k}d_h\le\delta m_k/4$ for every $k$. Take the table with weight $1-\delta$ and the seed with weight $\delta$, on disjoint sets of labels, and on a part of mass $d_h$ of the witness atom of the owner $i_k$ of $h$ replace the label $\sigma_{i_k}$ of that player by $h$. The prior is unchanged.

\emph{Least equilibrium.} (i) The seed labels still switch in their order: $\sigma_{i_k}$ has kept at least three quarters of its mass on its witness atom and all its other realizations, so its gain is at least $\delta\kappa_km_k/4$. (ii) Now run the proposed order of the table. Inside the witness atom of its owner the label $h$ faces at least the adopters $i_1,\dots,i_{k-1}$, so by monotonicity it gains at least $\kappa_kd_h$ there; on the atoms of the table it gains $(1-\delta)G_h$. Its gain is therefore positive, and every high label of the table switches. (iii) After (i) and (ii) the player $i_k$ adopts on every reassigned realization, as it does in the seed. Hence the remaining labels of the seed face the same configurations as in the seed experiment after $\sigma_{i_1},\dots,\sigma_{i_m}$: those that switch in the seed switch here, and the others end with nonpositive gains. (iv) The low labels of the table occur on its own atoms only and keep nonpositive gains. The iteration therefore ends at the law $(1-\delta)\nu+\delta\nu^{\rm s}$, where $\nu$ is the law intended by the table. Its distance from $\nu$ is at most $\delta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:log}]
For any atom $a$, use the polynomial coefficients of $q_a$ only as a calculation device. Take the positive probability envelope $\rho_t\propto r^{-|t|}$ for $t\in\mathbb Z$. For a fixed polynomial $Q$ with $Q(1)>0$, choose $r>1$ sufficiently close to one that the convolution $(Q*\rho)_t$ is positive for all $t$. Indeed for every monomial exponent $k$, the ratio $\rho_{t-k}/\rho_t$ lies between $r^{-|k|}$ and $r^{|k|}$, and can uniformly be made as close to one as needed. Use one such $r$ for all the $q_a$ and the corresponding rows for active nonbinding players (which evaluate to $\gamma_i>0$ at $1$). Give the adopter $i$ of atom $a$ started at $t$ the integer label $t+s_{ia}$, and activate labels in increasing order of their integers. Inside one atom the adopters carry distinct integers, the predecessors smaller ones and the successors larger ones. Hence, when the label $m$ of player $i$ is activated, on each of its realizations exactly the predecessors of $i$ in that atom have switched, and its unconditional gain is
\[
 \sum_a x_a c_{ia}\,(q_a*\rho)_{m-s_{ia}}
 =[X^m]\Bigl(\sum_a x_ac_{ia}X^{s_{ia}}q_a(X)\Bigr)\rho(X).
\]
For a binding player the polynomial in brackets is a row of $M(X)q(X)$ and vanishes. For an active nonbinding player it has the value $\gamma_i>0$ at $X=1$, so its convolution with $\rho$ is positive. Thus the normalized starting-position probabilities $(q_a*\rho)_t$ are nonnegative and sum to one. On this infinite calculation, the gain sequence is zero for every binding player and nonnegative for every other player, by convolution. No infinite starting chronology is used as an implementable experiment.

Keep starting positions $|t|\le T$ and renormalize each atom separately. The omitted tails are $O(r^{-T})$. The normalizing constants $Z_a=\sum_{|t|\le T}(q_a*\rho)_t=1-O(r^{-T})$ differ across atoms, so the gains of the interior labels of binding players are in general no longer exactly zero; but the sum over all labels of the absolute changes of the gains is $O(r^{-T})$. The true finite table uses label $t+s_{ia}$ for each adopter and the one pooled low label for nonadopters. Its ordered atom proportions are exact, so low obedience is unchanged, and the sum of all negative high-label numerators is $O(r^{-T})$ because payoffs are bounded. There are at most $2T+1+\max s_{ia}$ high labels per player. Apply Lemma~\ref{lem:repair} with $\eta=r^{-T}$. The resulting finite experiment gives the logarithmic bound.

If $M(1)$ has full row rank, choose a square column minor $B(X)$ invertible at $1$ and write the other columns as $C(X)$. A free column exists, because a square $M(1)$ with $M(1)\mathbf 1=0$ is singular. Set the free components to $(\det B(X)/\det B(1))\mathbf 1$ and the pivot components to $-\operatorname{adj}(B(X))C(X)\mathbf 1/\det B(1)$. This is a polynomial kernel and all components have value one at $1$ because $M(1)\mathbf 1=0$. The case of no binding active players uses $q=\mathbf 1$.
\end{proof}

\paragraph{Testing rank on an optimal face.}
For completeness, use the linear formulation in the companion \cite{decision}. Represent each state/final-adopter set by a directed subset lattice with an edge for each addition. A nonnegative flow from the empty set to the final adopter set specifies an ordered lift. Impose the state prior, nonnegative aggregate ordered gains, final pooled low obedience, and the reachable-player restriction. The objective is linear in the terminal masses. Conversely, any such flow decomposes into finite ordered atoms and the uniform-shift argument of Proposition~\ref{prop:fixed}, followed by Lemma~\ref{lem:repair}, approximates its value. The optimum of the flow problem therefore equals $V_*$.

For any proposed active-player set, first forbid all other actors and check that the restricted optimum is $V_*$. For each retained player, require that it occurs on some positive-mass path in a restricted optimizer. On this optimal face, take one point with maximal positive-edge support and every non-forced gain inequality slack, by averaging ordinary linear-program witnesses. All players in the proposed set now occur. If any witness with that same active set passes, the chosen point can pass: its binding set can only shrink, projecting any witnessed independent rows, and its allowed paths can only increase.

The path-decomposition issue does not require listing all paths. Every allowed complete path in the maximal support can be given positive mass simultaneously, by removing a sufficiently small amount along each path and decomposing the residual flow. To compute their gain span, propagate the span of augmented vectors $(g,1)$ through the acyclic subset lattice. Adding an edge with gain vector $v$ is the linear map $(g,t)\mapsto(g+t v,t)$. At a node take the span of incoming images; at terminals drop the last component and combine the spans across states and final sets. This uses polynomially many rational linear-algebra operations in the subset-lattice representation, which is polynomial in the explicit binary-action payoff table. Search the at most $2^n$ active sets to decide whether any passes. This remains polynomial in the explicit representation.

\section{Logarithmic budgets are generic}\label{sec:generic}

The rank hypothesis does more than certify particular examples. Payoffs with polynomial message requirements are exceptional in a precise sense.

\begin{theorem}\label{thm:generic}
Fix the numbers of players and states. There is a finite union $E$ of proper algebraic subsets of the space of adoption-gain tables $(g_i(\theta,S))$, not depending on the prior, with the following property. For every supermodular game whose table is outside $E$ and every full-support prior there are constants $C$ and $\varepsilon_0>0$ such that every limiting state/action law is within total variation $\varepsilon\le\varepsilon_0$ of the least-equilibrium law of an experiment with at most $C\log(1/\varepsilon)$ messages per player. The constants do not depend on the law, and no common dominance state is required. The supermodular tables outside $E$ are open and dense among the supermodular tables. Conversely, there is a nonempty open set of two-player, two-state supermodular games and priors on which, for the expected number of adopters, $c\rho_1^{K}\le V_*-V_K\le C\rho_2^{K}$ with constants $c,C>0$ and $0<\rho_1\le\rho_2<1$; there, value error $\varepsilon$ requires $\Theta(\log(1/\varepsilon))$ messages per player.
\end{theorem}

\begin{proof}[Proof of the generic bound]
Fix the support of ordered atoms, with duplicates pooled, and any subset of binding players who appear in that support. Temporarily omit the positive masses $x_a$ from the columns of $M(1)$; multiplication by a positive diagonal matrix preserves row independence. Player $i$'s unweighted row varies in a subspace $U_i$ of the coordinates indexed by the atoms. It is spanned by disjoint indicator vectors: one for each state and preceding-adopter set at which that player appears. Exactly the same primitive adoption gain is used on the atoms in one class, and that primitive is independent of the gain used on any other class of the player. Across players the primitive gains are separate coordinates. Each $U_i$ contains a nonzero nonnegative vector.

By the vector-space form of Rado's independence theorem \cite{rado}, for subspaces $(U_i)_{i\in I}$ one independent vector per subspace can be chosen exactly when
\[
 \dim\biggl(\sum_{i\in J}U_i\biggr)\ge |J|\quad\text{for every }J\subseteq I.
\]
To see sufficiency, if a nonempty proper subset attains equality, select independent vectors for it by induction and quotient by their span; the required inequalities follow by taking unions with the tight subset. Otherwise quotient by the line of any nonzero vector of the last subspace. Each proper-subset dimension loses at most one, so the remaining inequalities hold. Necessity is immediate. When independent representatives exist, some maximal minor is a nonzero polynomial in the primitive coordinates, so generic choices retain independence.

If the dimension inequalities fail, take a minimal violating subset $J$. Every proper subset has independent representatives, so the sum of subspaces indexed by $J$ has dimension $|J|-1$. For generic payoffs, the rows indexed by $J$ span this entire sum, since a proper subset of size $|J|-1$ already spans it. This sum contains a nonzero nonnegative indicator vector. No strictly positive vector of atom masses can be orthogonal to every one of these rows, contrary to their binding equations. Thus every feasible binding set must have full row rank generically.

There are finitely many supports and sets of players. Let $E$ be the union, over all supports and all sets $I$ of players appearing in the support for which the dimension inequalities hold, of the zero set of one nonzero maximal minor of the rows $(c_{ia})_{i\in I}$. Each of these sets is proper algebraic, and $E$ depends neither on the prior nor on the masses. Outside $E$, for every ordered lift with a given support, the argument above shows first that the dimension inequalities hold for its binding set (apply the contradiction to a minimal violating $J$: its subsets of size $|J|-1$ satisfy the inequalities, so their rows are independent) and then that its binding rows are independent. Supermodularity does not invalidate genericity: its strict version contains an open set in the primitive gain coordinates, so none of the nonzero polynomial conditions is forced by it. Theorem~\ref{thm:log} applies to every fixed limiting law.

For a uniform constant at a fixed prior, the subset-lattice formulation gives a compact polytope of limiting state/action laws. Indeed the limiting laws are exactly the targets of ordered lifts: necessity was noted in Section~\ref{sec:certificate}, and sufficiency is the uniform-shift argument of Proposition~\ref{prop:fixed} followed by Lemma~\ref{lem:repair}. The lifts with a given prior form a polytope and the target is a linear image. Select a logarithmic compiler for each of its finitely many vertices. Represent any target as a convex combination of vertices and draw one of their experiments with those weights, independently of the state, using disjoint labels for each vertex and player. Every vertex experiment has the same prior and labels identify their respective experiment, so least equilibria decompose across the branches. Total variation errors average and the alphabet size is at most the finite sum of the vertex bounds.
\end{proof}

\begin{proof}[An open family needing logarithmic budgets]
There are two players $A,B$ and two states $G,B_0$. The objective is the number of adopters. In $G$ all gains are positive. In $B_0$, player $i$ receives $-a_i<0$ if first and $b_i>0$ if second. Assume $a_Aa_B>b_A b_B$. Solve
\[
 \lambda_A a_A-\lambda_B b_B=2,\qquad
 \lambda_B a_B-\lambda_A b_A=2 .
\]
The weights are positive. Under the score equal to the number of adopters plus weighted gains, both full $B_0$ orders and the empty order tie at zero, while either singleton has negative score. Full adoption in $G$ at a maximizing order beats all partial outcomes there. Take the good-state prior small enough that its mass at a maximizing order can be balanced, player by player, by positive masses at both full $B_0$ orders, with room for empty $B_0$ mass. This follows by inverting the matrix with columns $(-a_A,b_B)$ and $(b_A,-a_B)$: the balancing masses are positive and proportional to the good-state prior. The ordered lift has zero aggregate gains and obedient low labels (empty $B_0$ only). It reaches the score ceiling. The two bad-state columns are independent, so Theorem~\ref{thm:log} approaches that ceiling with logarithmic budgets.

Any finite experiment with value deficit $\Delta$ has exceptional ordered mass $O(\Delta)$ and total activation gain $O(\Delta)$ for each player, by the same score decomposition as \eqref{eq:deficit}. In every efficient nonempty outcome the last adopter has gain at least a fixed positive constant. Traverse the experiment's legal order backward. For a given type, its mass outside realizations in which it is the last efficient adopter is bounded by the exceptional mass plus the union of realization events for later types (with two players, in an efficient nonempty outcome a type is either the last adopter or the first one, and in the second case the other player's type is activated later). Bounds on payoffs and the $O(\Delta)$ gain of the type imply its mass is $O(\Delta)$ plus a constant times that later union. Adding each type to the union gives total active mass at most $C^{2K}\Delta$ for some $C>1$. The efficient good-state packets require a fixed positive active mass for small $\Delta$, giving the logarithmic lower bound.

For an interior point take $a_i=2$, $b_i=1$, good-state first gains $(1,1)$ and second gains $(1.2,1.1)$ for $(A,B)$, and prior $1/10$ on $G$. The maximizing good order is unique, both balancing masses are strictly positive, and their sum is less than the bad-state prior. The inequalities are strict and the weights and masses vary continuously, so the argument applies on an open neighborhood.
\end{proof}

\section{A sharp rate for fixed offset schedules}\label{sec:smith}

The same algebra diagnoses the bottleneck when the logarithmic certificate fails. Here the target's ordered lift and offsets are fixed. The design chooses, for each atom $a$, a probability law $p_a$ for its starting position on a common window of $N$ consecutive integers; the adopter $i$ of atom $a$ started at $t$ carries the label $t+s_{ia}$, and labels are activated in increasing order. Let $b_N$ be the infimum over these designs of the sum, over all active players and all labels, of the negative parts of the unconditional activation gains. This is a measure of the required incentive repair in the restricted schedule, not a welfare lower bound against unrestricted experiments.

Work over the ring of rational functions with no pole at $X=1$. Its Smith form writes
\[
 U(X)M(X)V(X)=D(X),
\]
where $U,V$ and their inverses are regular at $1$, and the nonzero diagonal entries of $D$ are $(X-1)^{k_j}$, $k_j\ge0$. This is the usual elimination over a discrete valuation ring: take a nonzero entry of smallest order, move it to the first pivot, divide out its invertible factor, and subtract multiples to clear its row and column. Iterate on the remaining block. Put $y^0=V(1)^{-1}\mathbf 1$ and define
\[
 d_0=\min\{k_j : D_{jj}\not\equiv0,\ y^0_j\ne0\},
\]
with $d_0=\infty$ if this set is empty. Theorem~\ref{thm:smith} shows in particular that $d_0$ does not depend on the choice of $U$ and $V$.

\begin{theorem}\label{thm:smith}
If $d_0<\infty$ then $d_0\ge1$ and $b_N=\Theta(N^{-d_0})$. If $d_0=\infty$ then $b_N=O(e^{-cN})$ for some $c>0$ (and it can be zero). The lower bound $cN^{-d_0}$ also holds for the sum of the negative parts in any design with the fixed offsets and arbitrary integer starting positions in which every player uses at most $N$ labels.
\end{theorem}
\begin{proof}
Since $M(1)\mathbf 1=0$, a nonzero anchored diagonal entry with exponent zero is impossible. If $d_0=\infty$, start with $q(X)=V(X)y^0$, regular at $1$. Multiply by its common denominator normalized to have value one at $1$. This gives the polynomial kernel of Theorem~\ref{thm:log}; the pre-repair construction there gives the asserted bound.

For finite $d_0$, take the window to be $\{0,\dots,N-1\}$; a true start law for atom $a$ has generating polynomial $p_a(X)$ with nonnegative coefficients, degree at most $N-1$ and $p_a(1)=1$. For $X=1+\alpha/N$ and $\alpha>0$ small and fixed, each $p_a(X)$ differs uniformly from one by at most $e^\alpha-1$. Therefore a coordinate of $V(X)^{-1}p(X)$ with $y^0_j\ne0$ and $k_j=d_0$ stays bounded away from zero for large $N$. It follows from the diagonal form and regularity of $U$ that at least one component of $M(X)p(X)$ has magnitude at least $cN^{-d_0}$. Each binding gain polynomial has coefficient sum zero. The absolute sum of its coefficients is twice its negative mass, while evaluation at $1+\alpha/N$ multiplies their absolute values by at most $(1+\alpha/N)^{N+\max s_{ia}}=O(1)$. This proves the lower bound.

For the upper bound take $q(X)=V(X)y^0$ cleared to polynomials as before; $q(1)=\mathbf 1$ and $M(X)q(X)$ vanishes to order at least $d_0$. Convolve the coefficients of each $q_a$ with a normalized sampling on $\{0,\ldots,L\}$ of $[x(1-x)]^{d_0+1}$ on $[0,1]$, extended by zero, at $x=t/L$. The $d_0$th discrete difference of this envelope has absolute sum $O(L^{-d_0})$: the $d_0$th derivative of the extended bump is bounded, each step is $1/L$, and normalization is of order $L$. Thus multiplying the envelope by $M(X)q(X)$ gives binding gain sequences of absolute sum $O(L^{-d_0})$. Outside a fixed number of positions at the two boundaries the ratios at each finite offset are as close to one as needed, by taking that boundary width large enough relative to the fixed degrees. Hence each $q_a$ convolved sequence and each nonbinding gain sequence is positive there, as in the geometric proof. The boundary mass is $O(L^{-d_0-2})$. Clip negative starting coefficients and renormalize separately by atom; this changes gains by at most $O(L^{-d_0-2})$ in absolute sum. Taking $L=N-O(1)$ gives the result.

For the lower bound under a label cap instead of a date cap, let $S$ be the largest prescribed offset. Since the first adopter of an atom has offset $0$, every starting date is a used date. If two consecutive used high-label dates are separated by more than $\max\{1,S\}$, no packet crosses that gap; translate all packets on the later side to shrink the gap to $\max\{1,S\}$. This preserves each prescribed offset and all gain sums. After compressing the gaps, at most $nN$ occupied high-label dates have total width $O(N)$, so the same bound applies. The upper-bound tables already use at most $O(N)$ labels.
\end{proof}

\paragraph{Scope of the converse.}
Theorem~\ref{thm:smith} allows atom-specific starting distributions, but not changes of the ordered lift or its offsets. For example, with three equally likely states and intended full adoption, take the three gain columns $(1,1,-2)$, $(1,-2,1)$, $(-2,1,1)$ in the orders $(A,B,C)$, $(A,B,C)$, $(A,C,B)$. Set gains in those orders as listed and subtract ten for each missing predecessor to complete a monotone payoff table. With consecutive offsets the binding matrix, up to the common prior factor, has determinant $-3X^2(X-1)^2$ and rank two at $1$. Its unique anchored obstruction has order two. This architecture requires a quadratic rate of incentive repair; the computation is not a claim about its best unrestricted experiment. Proposition~\ref{prop:fixed} illustrates the separate reason fixed-target analyses can miss the rate for unrestricted value optimization.

\section{A complete classification for two players}\label{sec:two}

Theorem~\ref{thm:generic} governs almost all payoff tables, and the hierarchy shows why a general worst-case result cannot be logarithmic. For two players the exceptional cases can also be classified, including when the designer aims at a fixed outcome law.

\begin{theorem}\label{thm:two}
Consider a finite two-player binary-action supermodular game with real payoffs, a full-support prior, and a designer objective that is the minimum of finitely many affine functions of the state/action law. Let $V_K$ be the supremum of the objective over least-equilibrium laws of experiments with at most $K$ labels per player, and $V_*=\sup_KV_K$. Exactly one of the following holds:
\begin{enumerate}
\item[(i)] $V_K=V_*$ for all $K\ge K_0$;
\item[(ii)] $c\rho_1^{K}\le V_*-V_K\le C\rho_2^{K}$ for all large $K$, with constants $c,C>0$ and $0<\rho_1\le\rho_2<1$;
\item[(iii)] $c/K\le V_*-V_K\le C/K$ for all large $K$, with constants $0<c\le C$.
\end{enumerate}
Thus the least number of labels per player for value error $\varepsilon$ is bounded, $\Theta(\log(1/\varepsilon))$ or $\Theta(1/\varepsilon)$. With minus the total variation distance to a fixed law as objective, the same trichotomy holds for the approximation of a fixed limiting law. No common dominance state is needed. For rational data, with the objective given by its affine pieces or as a total variation distance, the three cases can be distinguished in polynomial time.
\end{theorem}

\paragraph{A single family of complete alternating charts.}
Consider actual least-equilibrium schedules, including final obedience for all low labels. Consecutive high labels of the same actor can be pooled, since their opponent's earlier adoption sets coincide. Pool all remaining labels into one low label per player: the final unconditional obedience numerators add. If no complete strict schedule uses both actors, there cannot be separate schedules with the two actors active singly, since a disjoint-label mixture with the same prior would activate both. Therefore all realized laws can already be implemented with a bounded alphabet by pooling the one active side. Otherwise, take a fixed complete strict schedule using both sides and concatenate independently labeled copies, each having the same prior. Merge any adjacent high labels for the same actor; pool the low labels across copies. This gives complete strict alternating orders with activation gains at least $c/k$ at every high rank, for a fixed $c>0$, along an arithmetic sequence of chart lengths. Counts of the two actors' ranks differ by at most one. The two possible endpoint conventions have identical interior inequalities; a terminal unmatched rank, if present, is handled by the same formulas. Any actual $K$-label experiment embeds in a chart of the family with at most $K+O(1)$ high ranks per side, after the merging and pooling just described, which do not change the law: use empty ranks to match endpoints, starting with an unused initial 0 if necessary. Conversely, every weak table on a chart in the family is the limit of strict complete tables with that cap, by mixing with the strict witness on that chart. Final low obedience survives by linearity. Therefore the weak chart values determine least-equilibrium alphabet growth up to an additive constant in the budget and with bounded gaps between consecutive chart lengths.

Let $J$ be the maximal terminal support among state/action measures with the prior and pooled low obedience, without imposing high activation. Every full-adoption atom is allowed, since the all-high law has no low constraints. Drop terminal atoms outside $J$, as they cannot occur in any chart. This does not change the primal problem, since their masses vanish on every table, and it is needed only for the bound on the low prices. Write $D_v$ for the vector of low gains on a terminal atom $v$, with zero for each adopting player. In the dual of the weak chart, state prices are $\tau_\theta$, high-rank gain prices $x_i,y_j\ge0$, and pooled low prices $\ell\ge0$. At every allowed atom,
\[
 \tau_\theta\ge W(v)-\ell\cdot D_v+
      \sum_{h\in S_v}\text{ordered gain of }h\,\times\,\text{its rank price}.
\]
For a linear objective $W$ is the designer payoff. For a finite concave polyhedral objective $U(\nu)=\min_b (W_b\cdot\nu+c_b)$, write the hypograph linear program; its dual mixes the affine pieces by simplex weights $\gamma$, so $W=\sum_b\gamma_b W_b$, and the objective is $\mu\cdot\tau+\sum_b\gamma_b c_b$. The new variables are bounded. For negative total variation distance to a fixed law, equivalently $W$ runs over the appropriate bounded sign cube, with the associated affine term in the target. This avoids exponential enumeration if the input is in standard total variation form.

There are uniform bounds for the global dual prices, including when some low constraints are always equalities. Evaluate the atom inequalities at the fixed complete strict witness. Its low contribution $-\ell\cdot\sum_v D_v\nu(v)$ is nonnegative, so summing against the witness gives
\begin{equation}\label{eq:sumprices}
 \sum_i x_i+\sum_j y_j\le Ck
\end{equation}
on a minimizing objective sublevel. In particular, each actor has at least one bounded rank price. Use their pair and the allowed full-adoption atom to get a uniform lower bound on every $\tau_\theta$, then an upper bound from the objective and full-support prior. For each $v\in J$, evaluate its upper-bound inequality at the minimum applicable high-rank prices (and their implied order, if both active). This yields $\ell\cdot D_v\ge-C$. Take one prior-and-low-obedient law positive on every atom in $J$, obtained by averaging support witnesses. Its scalar product with the low prices is nonpositive. Because its atom weights are positive, the lower bounds on $\ell\cdot D_v$ then also imply upper bounds on these quantities. The bounded vector $(\ell\cdot D_v)_{v\in J}$ is a nonnegative combination of the columns of the fixed matrix of low gains. Eliminate dependent columns in that representation until an independent subset remains. The resulting alternative nonnegative $\ell$ is uniformly bounded, by the inverse norm on finitely many independent subsets, and has unchanged action on every allowed atom. Thus all global parameters can be restricted to a fixed compact box for the necessary estimates, regardless of chart length.

The two orders of the full-adoption atom give planar halfplanes $P,Q$, required at $(x_i,y_j)$ for $i\le j$ and $i>j$, respectively. Their normals are constant and their right sides affine in the global dual parameters. State-only and single-coordinate inequalities, and the rows $x\ge0$, $y\ge0$, are already shared. Single-coordinate rows of either collection can also be treated as shared on interior ranks: each interior coordinate has partners of both orders. Removing the boundary ranks for necessary estimates loses only a bounded number of steps. For the static comparison, require both $P$ and $Q$ at one common price pair $(x,y)$; the resulting value $v_\infty^{\rm stat}$ is an upper bound on the weak chart values $v_k$.

\paragraph{Conflicting rows.}
The planar system $P\cap Q$ is nonempty exactly when every minimal nonnegative dependence among its row normals passes its right-side test. Such dependences have at most three rows: two opposite parallel rows, or a nonparallel triangle, by the planar form of Farkas' lemma. State-only rows are already exact. Obstructions internal to one collection never occur.

For a violated triangle with two rows in $P$ and one in $Q$, the two $P$ rows form a wedge with vertex $(x_*,y_*)$. The left side $a x+b y$ of the $Q$ lower bound is maximized on the wedge at the vertex, and decreases strictly along either ray. Thus on the wedge it is at most $c-\delta-c_0|x-x_*|$, if $Q$ asks for at least $c$ and the rescaled right-side violation is $\delta>0$. Here $c_0>0$ is fixed by the normals, and a vertical ray does not obstruct the inequality. Evaluating at $(x_i,y_i)$ in $P$ and $(x_{i+1},y_i)$ in $Q$ yields signed drift in $z_i=a x_i$: $z_{i+1}-z_i\ge\delta+c_1|z_i-a x_*|$. If $a=0$ the two adjacent pairs are already impossible. For two rows in $Q$ and one in $P$ use $(x_{i+1},y_i)$ and $(x_{i+1},y_{i+1})$ and the signed $y$ coordinate. Near the vertex a distance interval of size $\delta$ takes only a bounded number of steps; on successive geometrically increasing distance intervals the same is true because drift is at least a fixed multiple of distance. The endpoints have size $O(k)$ by \eqref{eq:sumprices}, and the vertex is bounded on the state-price sublevel set. Thus every triangle violation is $O(\rho^k)$ for some fixed $\rho<1$.

A crossing parallel violation not along an axis can be normalized as
\[
 P: w-z\le u,\qquad Q:w-z\ge l,\qquad \delta=l-u>0,
\]
where $z=\alpha x,w=\beta y$ for signed nonzero constants. Then $z_i-z_{i+1}\ge\delta$ and $z_{i+1}+l\le w_i\le z_i+u$. On the middle half of the order, $z_i$ is uniformly bounded by signs, monotonicity, and \eqref{eq:sumprices}; $w_i$ is bounded between the adjacent values. Hence $\delta=O(1/k)$. Axis conflicts are exact by the shared interior constraints. By the linear inequality error bound, projecting the global dual prices onto the finite list of static feasibility inequalities costs $O(1/k)$. This proves $v_k\to v_\infty^{\rm stat}$ and the universal inverse-error upper bound for the two-player value. The linear error bound used here and below holds for real data: at a nearest point of a nonempty polyhedron, express the displacement as a nonnegative combination of a linearly independent set of active normals. The coefficients sum to at most a fixed constant times its norm, and multiplying by the residual inequalities bounds that norm by a constant times the maximum residual.

\paragraph{Only one slope can support slow convergence.}
Fix a violated crossing parallel pair, with $u$ the tightest $P$ upper and $l$ the tightest $Q$ lower at that slope. Every other, nonparallel row, evaluated on the line $w=z+u$ at $z_i$, can be violated by at most $C(z_i-z_{i+1})$. This follows by comparing with $(x_i,y_i)$ for a $P$ row, or $(x_{i+1},y_i)$ for a $Q$ row, using the adjacent price bounds. Intersect the nonparallel line constraints to get an interval $[L,U]$, within a fixed compact interval slightly wider than the range of the middle ranks. Its endpoints are maxima and minima of affine functions of the global prices. Outside the interval the signed drift is at least proportional to the distance from the interval, and also at least $\delta$. If $L>U$ use the singleton midpoint: at either side one row has violated distance at least the distance to the midpoint. Counting geometrically spaced distance bands outside and using the cumulative drift inside gives
\begin{equation}\label{eq:width}
 k\delta\le C (U-L)_++ C\delta\log(C/\delta).
\end{equation}
If a crossing pair at another slope is also violated, those two rows are nonparallel and inconsistent on the first line. This forces $(U-L)_+=0$, hence the first gap is exponentially small. Opposite directions at the same slope contradict the signed drift.

A width check must also use distant cross-order pairs. A $P$ lower bound $w-z\ge L_P$ gives $(k-O(1))\delta\le u-L_P$ from the first/last $P$ pair, and a $Q$ upper bound $w-z\le U_Q$ gives $(k-O(1))\delta\le U_Q-l$ from the opposite extremal pair. In \eqref{eq:width} one can therefore replace $(U-L)_+$ by the minimum $W(\tau)$ of it and these strip widths when present, changing only constants. All widths are piecewise affine; positive parts extend them as Lipschitz functions to nearby prices.

\paragraph{Chambers and widths.}
Write $\tau$ for the vector of all global dual prices, including the low and objective multipliers, and $\mathcal S$ for the polyhedron of those $\tau$ at which the static system is solvable. A row of $P$ and a row of $Q$ form a \emph{crossing pair} if their normals are opposite and not parallel to an axis. Normalize the pair as $P\colon w-z\le u(\tau)$ and $Q\colon w-z\ge l(\tau)$, and put $\delta(\tau)=l(\tau)-u(\tau)$. Its \emph{chamber} $\mathcal C$ is the set of $\tau$ such that (1) the static system without the rows $w-z\ge l'$ of $Q$ is solvable, and so is the static system without the rows $w-z\le u'$ of $P$; (2) $u\le u'$ and $l\ge l'$ for all these rows; (3) $\delta(\tau)\ge0$. Thus $\mathcal C\cap\{\delta=0\}\subseteq\mathcal S$. Let $[L(\tau),U(\tau)]$ be the set of $z$ for which the point $(z,z+u(\tau))$ satisfies every row of $P$ and of $Q$ that is not parallel to the pair and every shared row, including $x\ge0$ and $y\ge0$. Let $W(\tau)$ be the minimum of $(U-L)_+$, of $u-L_P$ over the rows $w-z\ge L_P$ of $P$, and of $U_Q-l$ over the rows $w-z\le U_Q$ of $Q$. Finally let $F$ be the set of $\tau\in\mathcal C$ with $\delta(\tau)=0$ and objective $v_\infty^{\rm stat}$.

\begin{lemma}\label{lem:inv}
If for some crossing pair there are $\tau^*\in F$ with $W(\tau^*)>0$ and $\tau^\dagger\in\mathcal C$ with objective below $v_\infty^{\rm stat}$, then $v_\infty^{\rm stat}-v_k\ge c/k$ for all large $k$. Otherwise $v_\infty^{\rm stat}-v_k\le C\rho^k$ for some $\rho<1$.
\end{lemma}

\begin{proof}
For the first assertion, on the segment from $\tau^*$ to $\tau^\dagger$ take weight $t=c/k$ on $\tau^\dagger$. Choose a starting point $z_1$ inside the line interval for $\tau^*$, away from the finitely many boundary equalities for nonparallel rows. Define $z_i=z_1-(i-1)\delta(t)$ and $w_j=z_j+u(t)$. For every $i\le j$ the parallel $P$ upper bound is satisfied, and for every $i>j$ the $Q$ lower bound is satisfied. The opposite strip bounds follow from positive width and the small total drift $k\delta(t)$; all nonparallel and shared rows hold on all cross pairs by strict interior slack and proximity, choosing $c$ small. Thus the dual has a feasible improvement of order $1/k$, and $v_\infty^{\rm stat}-v_k\ge c/k$.

For the second assertion let $\tau^k$ be optimal global prices of the chart of length $k$ in the compact box. Every static certificate other than a crossing gap is violated at $\tau^k$ by at most $C\rho^k$. By \eqref{eq:width} and the remarks after it, either all crossing gaps at $\tau^k$ are at most $C\rho^k$, or the larger gaps belong to one slope and one direction. In the first case the linear error bound gives a point of $\mathcal S$ within $C\rho^k$ of $\tau^k$, so $v_\infty^{\rm stat}-v_k\le C\rho^k$. In the second case take the pair with the largest gap $\delta_k$; then $\tau^k$ is within $C\rho^k$ of its chamber $\mathcal C$. If no point of $\mathcal C$ has objective below $v_\infty^{\rm stat}$, again $v_\infty^{\rm stat}-v_k\le C\rho^k$. Otherwise $W=0$ on $F$ by hypothesis. Since $\delta_k\to0$ and $v_k\to v_\infty^{\rm stat}$, compactness gives $F\ne\emptyset$ for large $k$, and the linear error bound gives a point of $F$ within $C(\delta_k+\rho^k)$ of $\tau^k$. As $W$ is Lipschitz, $W(\tau^k)\le C(\delta_k+\rho^k)$, and \eqref{eq:width} becomes $k\delta_k\le C(\delta_k+\rho^k)+C\delta_k\log(C/\delta_k)$, which forces $\delta_k\le C\rho_1^k$ for some $\rho_1<1$. There are finitely many crossing pairs, so the constants are uniform.
\end{proof}

\paragraph{Flow form of a weak chart.}
A \emph{place} is a pair $(\theta,S)$ of a state and a set of adopters. In a weak chart let $f_t(\theta,S)\ge0$ be the mass that the label of rank $t$, owned by the player $i\notin S$, moves from $(\theta,S)$ to $(\theta,S\cup\{i\})$. The inventories, which start from $\mu_\theta$ at $(\theta,\emptyset)$ and change by these moves, are nonnegative, and a move of rank $t$ draws on the inventories after rank $t-1$. The gain $\sum_{\theta,S}f_t(\theta,S)g_i(\theta,S)$ of every rank is nonnegative, and the final inventories satisfy pooled low obedience. Conversely every array $(f_t)$ with these properties comes from a weak chart with the same final law: tag the mass in each place by the labels that moved it there, and let each later move draw on the tags present in any proportion. Gains and the final law depend on the array only.

\begin{lemma}\label{lem:geo}
Either some finite weak chart attains $v_\infty^{\rm stat}$, or there are $c>0$ and $\Lambda>1$ such that every weak chart with $T$ high ranks has value at most $v_\infty^{\rm stat}-c\Lambda^{-T}$.
\end{lemma}
\begin{proof}
For each player $i$ the cone of vectors $(f(\theta,S))_{S\not\ni i}\ge0$ with nonnegative gain has finitely many extreme rays; normalize them to total mass one and let $\kappa>0$ be the least positive coordinate of a normalized ray. Each rank moves a nonnegative combination of rays of its owner. An \emph{aggregate array} consists of totals $v_r\ge0$ of the rays and of final masses $F\ge0$ on the places, such that $F$ is the initial inventory plus $\sum_rv_r(\mathrm{out}_r-\mathrm{in}_r)$ and satisfies pooled low obedience. The aggregate arrays form a polytope $\Pi$, since each unit of ray mass raises the expected number of adopters by one. The objective is a concave polyhedral function on $\Pi$ with maximum $v_\infty^{\rm stat}$, and every weak chart gives a point of $\Pi$ with its value.

Define a decreasing sequence $\mathcal A_0\supseteq\mathcal A_1\supseteq\cdots$ of sets of coordinates (rays and final places), starting with all coordinates. Given $\mathcal A_n$, let $\Pi_n$ be the set of maximizers on $\Pi$ that vanish outside $\mathcal A_n$. If $\Pi_n=\emptyset$, stop. Otherwise remove from $\mathcal A_n$: (a) the coordinates that vanish on $\Pi_n$; then (b) the rays not reached by the forward closure, which starts from the places $(\theta,\emptyset)$ and repeatedly adds a remaining ray all of whose input places are present, together with its output places; then (c) the rays not reached by the backward closure, which starts from the remaining final places and repeatedly adds a remaining ray all of whose output places are present, together with its input places. If nothing is removed, stop. There are at most as many iterations as coordinates.

\emph{The procedure stops with $\Pi_n\ne\emptyset$.} Take a point of $\Pi_n$ that is positive on all of $\mathcal A_n$. Its rays can be fired from the initial places in the order of the forward closure and, backwards, from its final places. This is the reachability criterion for continuous Petri nets \cite{fh}, and it yields a finite sequence of moves with the prescribed totals: small amounts fired along the forward closure make every needed place positive, small amounts are reserved along the backward closure, and the remaining totals are split into many equal parts, along which all inventories stay positive. Consecutive moves of rays of one player form one rank, because a player's rays never draw on places filled by the same player. The result is a finite weak chart with value $v_\infty^{\rm stat}$.

\emph{The procedure stops with $\Pi_n=\emptyset$.} Let a weak chart with $T$ high ranks have value $v_\infty^{\rm stat}-e$, and let $\phi_n$ be the mass that its aggregate array puts on the coordinates outside $\mathcal A_n$. We claim $\phi_{n+1}\le C\Lambda^{T}(e+\phi_n)$ with constants that depend on the game only. (a) By the linear error bound the array is within $C(e+\phi_n)$ of $\Pi_n$, so it puts at most $C(e+\phi_n)$ on the coordinates that vanish on $\Pi_n$. (b) Let $U$ be the set of places not reached by the forward closure, and $I_t(U)$ the inventory of the chart on $U$ after rank $t$, so $I_0(U)=0$. A remaining ray with no input in $U$ has no output in $U$. A ray removed in (b) draws at least $\kappa$ per unit from $U$, so rank $t$ fires at most $I_{t-1}(U)/\kappa$ of such rays, and $I_t(U)\le(1+1/\kappa)I_{t-1}(U)+\psi_t$, where $\psi_t$ is the mass of previously removed rays fired at rank $t$. Hence the rays removed in (b) carry at most $T(1+1/\kappa)^{T}/\kappa$ times the mass removed before. (c) Let $U'$ be the set of places not reached by the backward closure. The final inventory on $U'$ was bounded in (a). Every remaining ray that draws on $U'$ is removed in (c), and a ray removed in (c) deposits at least $\kappa$ per unit into $U'$, where it remains at least until the next rank. Reading the chart backwards gives the same recursion for the inventories on $U'$. This proves the claim. If $\Pi_n=\emptyset$, compactness gives $c_0>0$ with $e+\phi_n\ge c_0$ for every point of $\Pi$ with value $v_\infty^{\rm stat}-e$, and the claim, used at most as many times as there are coordinates, gives $e\ge c\Lambda^{-T}$ with new constants.
\end{proof}

\paragraph{Proof of Theorem~\ref{thm:two}.}
If no experiment activates both players, case (i) holds with $K_0=2$. Otherwise $V_K$ lies between the values $v_k$ of two charts of the family whose numbers of high ranks differ from $2K$ by a constant, and $V_*=v_\infty^{\rm stat}$. By Lemma~\ref{lem:geo} either some $v_k$ equals $v_\infty^{\rm stat}$, which is case (i), or $v_\infty^{\rm stat}-v_k\ge c\Lambda^{-k}$. In the latter situation Lemma~\ref{lem:inv} gives case (iii), together with the upper bound $O(1/k)$ proved above, or case (ii).

\paragraph{Recognition with rational input.}
The bounded case comes first by the support LP and closures just described; for two players the number of rays in the support test is at most quadratic in the number of states. Otherwise enumerate the planar minimal dependences (at most cubic in the number of rows) and crossing chambers. For each chamber, LPs test for a strictly better price and for a static optimum with positive width. The latter asks for two distinct line points with all nonparallel inequalities valid and every restrictive parallel strip width positive. No artificial box is needed in these tests: a positive boxed width implies an unboxed one, and sufficiency can use any finite interior segment. Strict feasibility is decided by maximizing a shared slack. A chamber passing both tests yields the inverse rate; otherwise the rate is logarithmic. For an unattainable target, the classification concerns convergence to its best achievable distance, not convergence to zero. All computations are polynomial in the rational explicit input.
\section{Conclusion}

For a fixed game in the construction there are two sources of scarcity. Departing from the efficient ordered outcomes consumes designer payoff. Using more stages can rotate the small amount of probability furnished by those departures through a tier many times. In the upper bound, each tier turns an amount $b_j$ into $qb_j$ for the next tier, with every intermediate amount accounted for by an actual signal tuple. The lower bound shows why a more elaborate correlation across the same number of labels cannot do better in order. The driving constraint is not a lack of aggregate willingness to adopt: the weak construction balances every activation. It is the order in which those gains can be used.

The exponents are existential across games of increasing size, not a comparative static in the payoffs of a single game. We do not claim that $d$ exhausts the possible exponents for a given player count, or that this construction satisfies a common state in which adoption is strictly dominant for all players. The last restriction is not needed for the general bounded-message problem, but a hierarchy under that additional restriction is a separate question. By Theorem~\ref{thm:generic} the power rates do not persist on any open set of payoff tables: outside the exceptional set the value gap decays geometrically in $K$.

\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, Astra~6.2 (OpenAI) and Claude Fable~5.2 (Anthropic), inside his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the results, their proofs, the first programs and the first draft were obtained mainly with Astra~6.2; Claude Fable~5.2 was used for the separate checks described below and for the corrections that came out of them. The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, Claude Fable~5.2, which checked the arguments separately and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the claims:} Theorems~\ref{thm:main} to~\ref{thm:two}, Lemmas~\ref{lem:cuts} to~\ref{lem:geo}, Proposition~\ref{prop:fixed}, the open family of Section~\ref{sec:generic} and the example of Section~\ref{sec:smith} are proved in the text; the proofs contain no computer-assisted step. The text proves the form of Rado's theorem \cite{rado} that it uses. Quoted and not proved here: that infinite or measurable type spaces do not raise $V_*$, and that order $1/\varepsilon$ messages suffice for every limiting law, both from the companion paper \cite{decision} (the second is also derived here, in the proof of Proposition~\ref{prop:fixed}); the reachability criterion for continuous Petri nets of Fraca and Haddad \cite{fh}, used in the proof of Lemma~\ref{lem:geo}; and the results of the other works discussed in the introduction. Every proof was checked again, step by step, in a separate AI-assisted check; the proofs of Lemmas~\ref{lem:cuts}, \ref{lem:repair} and~\ref{lem:geo}, the precise statements of Theorems~\ref{thm:main}, \ref{thm:generic} and~\ref{thm:two} and of Proposition~\ref{prop:fixed}, and the definitions of Sections~\ref{sec:certificate}, \ref{sec:smith} and~\ref{sec:two} were written out in full there and are the ones given here. For $d=2,3,4$ the complementarities, the strict monotonicity of the objective and the score table of Section~\ref{sec:payoffs} were checked in exact arithmetic on all ordered outcomes (455, 19,570 and 1,424,813 of them). For $d=2$ and $3$ the linear program over ordered outcomes was solved exactly; its optimum is $4p$, with an exact primal point and an exact dual certificate. The construction of Section~\ref{sec:upper} was rebuilt in exact arithmetic by two separate programs for $d=2$ to $5$ and $q=1$ to $10$, with the least equilibrium computed from the joint law of labels: every scheduled label was strictly profitable at its step, every low label had a strictly negative final gain, the weak loss was exactly $(3/2)h$, the strict loss at $\xi=1-h$ lay between $2.20h$ and $2.31h$, the inequalities of Lemma~\ref{lem:cuts} held at every cut, and $f_jK^{d-j}$ stayed bounded and bounded away from zero. For $d=2$ the best payoff under weak incentive inequalities over all activation orders and all joint laws, an upper bound on $V_K$, was computed exactly: its gap to $4p$ is $3/28$ for $K=2$ (by two separate programs), $3/70$ for $K=3$ and $1/42$ for $K=4$ in a restricted search. Lemma~\ref{lem:repair} was tested by an exact program on a game without a dominance state, for uniform shifts over $12$ to $100$ starting positions: the least equilibrium, computed directly, was the intended mixture, at a total variation cost proportional to the inverse of the number of positions. For the open family of Section~\ref{sec:generic}, the polynomial kernel and finite experiments with $11$ to $67$ labels per player were built exactly, and the total variation distance of their least equilibrium to the target fell from $0.11$ to $0.0013$; the exact best values with $K$ labels (all activation orders for $K\le4$, alternating orders up to $K=10$) have gaps $0.64$ and $0.255$ for $K=1,2$ and then exactly one quarter of the previous gap at each further label; and 2,000 random rational perturbations of all data within $1/100$ kept every strict inequality. The determinant and the order $d_0=2$ in the example of Section~\ref{sec:smith} were computed exactly. In a two-player example of the inverse class the exact best value with $K$ labels is $(6K-9)/(6K-8)$ for $K=2$ to $12$. Floating-point linear programs gave further evidence: 459 random real tables with binding players all had full row rank, while 41 rank-deficient integer tables were detected; in the example of Section~\ref{sec:smith}, $N^2b_N$ rose from $1.78$ to $2.59$ for $N=4$ to $64$; the weak chart program reproduced the exact frontier of the companion paper \cite{rate} for $\rho=1/2,1,2$ and $K=3$ to $12$; on all 81 tables of a two-player family with three states and on 42 further games, the criterion of Lemma~\ref{lem:inv} agreed with the rate seen in the chart program, the inverse rate occurring exactly on the zero set of the exceptional polynomial of Section~\ref{sec:generic}; and 280 random two-player games showed no inverse rate. No case contradicted the text. References to Morris, Oyama, and Takahashi are to the published article and its supplement, and those to Li, Song, and Zhao to the working-paper version; the published version may differ. The other works discussed in the text are cited only for their main stated results, and we have not checked their proofs. We did not find an earlier result on how fast the designer's optimal value converges in the number of private messages under smallest-equilibrium selection, an earlier hierarchy of power rates or an earlier generic logarithmic bound.

\textbf{Limits:} Actions are binary, the games are supermodular and finite, and experiments have finitely many messages. The hierarchy is an existence result: for each $d$ one game with $2d$ players and $3d+1$ states, with explicit constants $c_d$ and $C_d$ whose ratio grows with $d$; whether other exponents occur for a given number of players is not settled, and by Theorem~\ref{thm:generic} the power rates occur only on an exceptional set of payoff tables. Theorem~\ref{thm:smith} concerns a fixed ordered lift with fixed offsets, not unrestricted experiments. The machine checks of Theorem~\ref{thm:main} cover $d\le5$ (the score table $d\le4$) and caps $K\le4$; for $K=4$ only activation orders with three active labels per player, with the other players at their low label, were searched. In the proof of Theorem~\ref{thm:two} the uniformity of the constants over the first and last ranks of a chart and over the two endpoint conventions is not written out, and the proof of Lemma~\ref{lem:inv} uses the estimates of the paragraphs before it as they stand. The polynomial-time tests of Theorems~\ref{thm:log} and~\ref{thm:two} are proved but were not implemented; for an objective with several affine pieces or given as a total variation distance, the recognition step of Theorem~\ref{thm:two} was checked by hand only, and the criterion of Lemma~\ref{lem:inv} was tested only for linear objectives. The tests on random tables and the tests of Sections~\ref{sec:smith} and~\ref{sec:two}, except those stated above as exact, are floating-point linear programs that read rates from finitely many sizes; they are evidence, not proof. For the results of Rado and of Fraca and Haddad we rely on their statements and have not checked their proofs. The proof in \cite{decision} that infinite type spaces do not raise $V_*$ was not checked again here. The checks share the limits of AI-assisted checking, and the results have not yet been peer reviewed.

{\sloppy\textbf{Programs and saved outputs:} The nine programs are written in Python~3 and are at \url{https://github.com/tatashbar/private-message-capacity-hierarchy-of-rates}, in the folder \texttt{code}. They use the standard library and exact rational arithmetic; \texttt{check\_small\_cap\_lp.py} uses scipy, if it is installed, only to screen activation orders in floating point for $K=3$. \texttt{check\_game\_and\_ordered\_lp.py} (about 3 minutes) checks the game of Section~\ref{sec:payoffs} for $d=2,3$ and solves the linear program over ordered outcomes exactly. \texttt{check\_hierarchy\_construction.py} (about 2 minutes) checks the score table for $d=2,3$ and builds the weak and strict experiments of Section~\ref{sec:upper} for $d=2$ to $5$ and $q=3,4,10$; \texttt{check\_construction.py} (about 20 seconds) builds them separately for $d=2$ and $3$ with $q$ up to $10$; both compute the least equilibrium from the joint law of labels. \texttt{check\_small\_cap\_lp.py} (about 50 minutes for $K=2$) computes, for $d=2$, the best payoff under weak incentive inequalities over all activation orders. \texttt{check\_algebra\_controls.py} (under 30 seconds) and \texttt{check\_algebra\_examples.py} (about 2 minutes) treat the example of Section~\ref{sec:smith} and the open family of Section~\ref{sec:generic}; the second builds finite experiments and computes their least equilibrium. \texttt{check\_two\_player\_small\_cap.py} (about 4 minutes) computes exact best values with small alphabets for the open family and for a two-player example of the inverse class, which is written out in \texttt{code/README.md}; \texttt{check\_two\_player\_prices.py} (under a minute) checks explicit dual prices for that example, which bound its weak chart value by $1-1/(100k)$ for $k=2$ to $40$. \texttt{check\_interleaved\_variant.py} (about 20 minutes) checks a variant of the game that is not treated in this paper: in the states $F_j$ with $j<\ell$ the order is $D_j,A,C_{j+1},C_j$, and the schedule and masses differ from those of Section~\ref{sec:upper}. The file \texttt{code/README.md} gives the command of each program and what it does not check; the saved outputs are in \texttt{code/outputs}. The proofs establish the results; the programs check concrete instances.\par}

\end{document}